\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Counting and perfect sampling with unbounded positive modes},
 pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\op}{\mathrm{op}}

\allowdisplaybreaks[1]
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}

\newcommand{\KL}{\operatorname{KL}}
\newcommand{\blkdiag}{\operatorname{blkdiag}}

\title{\bfseries Counting and perfect sampling\\
with unbounded positive modes}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic fully polynomial approximation scheme
for the partition function of a signed pairwise model whose
interaction matrix lies at bounded Frobenius distance from a
positive semidefinite matrix of fixed rank. The large positive
eigenvalues and the external fields can be exponentially large
in their encoding lengths. We allow explicit state lists and
local feature dimensions that grow with the input.
For the positive semidefinite fixed-rank case alone,
computing the log partition function to $p$ fractional bits
takes time polynomial in $p$ and the input length.
Two techniques give the result. A Gaussian interpolation with
sequentially chosen complex dilations handles a bounded
Frobenius residual without a pointwise diffuseness assumption.
A hyperplane arrangement localizes the relevant Gaussian mass
of the positive directions independently of their strength.
The squared residual bound need only hold on the off-diagonal blocks, even without a diagonal completion as input. The general model admits perfect sampling in expected
polynomial bit time. As a consequence one can optimize
the bounded residual in a supervised pairwise likelihood
to global empirical accuracy with a prescribed positive component.
The polynomial exponents depend on the rank and residual
bounds. The results concern computational complexity.
\end{abstract}

\section{Model and result}
At each site $i\in[n]$ there is a nonempty finite alphabet
$\cA_i$ given by an explicit list, with a rational log weight
$h_i(a)$ and a rational feature $s_i(a)\in\R^d$ satisfying
$\|s_i(a)\|\le1$. Put $s(a)=(s_i(a_i))_i$ for a joint state.
Let $M$ be a rational symmetric matrix of $d$ by $d$ blocks.
We allow nonzero diagonal blocks. Define
\[
 E(a)=\sum_i h_i(a_i)+\tfrac12s(a)^\top M s(a),\qquad
 Z=\sum_a e^{E(a)},\qquad p(a)=e^{E(a)}/Z.
\]

\begin{theorem}\label{thm:main}
Fix $b\ge1$ rational and a nonnegative integer $r_0$. Suppose
\begin{equation}\label{eq:profile}
 \min_{\substack{P\succeq0\\\mathrm{rank}(P)\le r_0}}
 \|M-P\|_F\le b .
\end{equation}
The input need only give $M$. The dimension $d$ is part of the
input. For rational $0<\epsilon<1$, the following hold.
\begin{enumerate}
\item We can approximate $\log Z$ deterministically within
additive $\epsilon$ in time polynomial in the input bit length
and $1/\epsilon$.
\item If $M$ itself is positive semidefinite of rank at most $r_0$,
the time is polynomial in the input bit length and
$\log(1/\epsilon)$.
\item The law $p$ admits exact sampling with unbiased
random bits in expected polynomial time under \eqref{eq:profile}.
\end{enumerate}
No bound on the numerical magnitude of the positive component
or the log weights enters these polynomials beyond input bit length.
\end{theorem}

\paragraph{Parameter dependence.}
Let $N\ge2$ be the total binary input length, including the rational
tolerance when applicable. Put $u=\lceil\log_2(2/\epsilon)\rceil$
and $B=b+1$. The following bounds count bit operations. The exponents
have absolute implied constants.
\begin{align*}
 \text{general count}\quad &N^{O(1+r_0+b^2)}\,2^{O(B^{14}(B^2+u))},\\
 \text{positive semidefinite count of rank at most }r_0\quad
 &N^{O(1+r_0)},\\
 \text{perfect sample (expected)}\quad
 &N^{O(1+r_0+B^{14})}\,2^{O(B^{16})}.
\end{align*}
In the second line the dependence on precision is polynomial in
the bit length, independently of $b$. The first line separates the cost of the spatial grid from
that of the expansion.
The degrees grow with the parameters, and the constants can be large.
For the off-diagonal variant replace $b$ by $10b$ and allow
a further factor $N^{O(1+r_0^2)}$ for the general count and sample.

Corollary~\ref{cor:offdiag-extension} proves parts 1 and 3
under the weaker promise that only off-diagonal blocks need fit.
This matters even for signs $s_i=\pm1$, where the given diagonal
can be changed at the cost of a known energy shift. For instance,
consider $M_{ij}=v_i v_j$ for $i\ne j$ with diagonal set to zero.
Its distance to the positive semidefinite cone can be large even though the
off-diagonal representation has rank parameter one. The
condition permits an arbitrary \emph{fixed} inverse temperature
by enlarging $b$. It does not cover the usual $n^{-1/2}$
spin-glass scale. Taking $s_i(a)$ to be a coordinate vector covers arbitrary pair tables with
bounded total sum of squared entries. Unused dimensions can be padded
by zeros. Throughout, $\|\cdot\|_F$ is Frobenius norm and
$\|\cdot\|_{\op}$ is spectral norm.
The main subproblem uses a zero-block-diagonal residual $J$ with $\|J\|_F\le b$, initially with $M=J$. For this subproblem define
\begin{equation}\label{eq:rows}
 w_i=\|J_{i,:}\|_F^2/b^2,\qquad \sum_i w_i\le1,\qquad
 \|J\|_{\op}\le\|J\|_F\le b .
\end{equation}
Isolated sites can always be summed out separately.

\paragraph{Why the norm condition is different.}
Take an even square $n$ and a perfect matching with edge weights $1/\sqrt n$.
Its Frobenius norm is one. A bound
$|J_{ij}|\le B\sqrt{v_i v_j}$ with $\sum_i v_i\le1$ would require
$B\ge\sqrt n$, by summing $v_i+v_j\ge 2/(B\sqrt n)$ over the
matching. The matching itself is easy to count. The issue is that
our theorem also allows these edges on top of arbitrary dense weak
couplings. The algorithm does not assume a known decomposition.

\paragraph{Output size.}
A rational field with few bits can have enormous magnitude.
For example $e^{2^k}$ cannot be written in ordinary fixed-point
notation in time polynomial in $k$.
We return a rational approximation to $\log Z$.
Equivalently compute a relative approximation to $Z$ using a
binary mantissa and an integer exponent in binary. Indeed
$|\log Z|$ is bounded by
$\sum_i\max_a|h_i(a)|+n\|M\|_F/2+\sum_i\log|\cA_i|$,
which has polynomial bit length as an upper bound after rounding
up the terms. Choose an integer $j$ within two of
$\log Z/\log 2$ by computing $\log 2$ to enough guard bits.
Compute $\log Z-j\log 2$ and exponentiate on a bounded interval.
An additive logarithmic tolerance $\epsilon/2$ suffices for the
usual relative tolerance $\epsilon$.

\paragraph{Relation to previous work.}
Yi \cite[Thm.~1.2]{yi} gives a deterministic FPTAS for the
zero-field sign case with $|J_{ij}|\le b/n$ under
$\lambda_{\max}(J)\le 1-\delta$ for constant $\delta>0$.
That work identifies diffuse Gaussian coordinates and vanishing
low-order terms as a route to summable support expansions.
It also points out the role of the absent linear term and
asks about surviving modes in Section 5.
We address the external-field and large positive mode issues for
spin systems. The question of deterministic counting under a
spectral bound \emph{alone} is distinct and is not addressed.
Our expansion estimates a Taylor remainder at probability mixtures
of one-site laws, avoiding a bound on the sum of absolute values
of all large-support coefficients.
The enumeration in Section~\ref{sec:trunc} handles both large row masses and the concentration of individual edges within light rows. An independent enumeration of the monomials of a rotated quadratic removes a dimension restriction in the remaining finite integral.

For low-rank binary models, Park, Yang, Yun and Shin
\cite[Theorem~3 and equation~(10)]{park} already obtained a
deterministic approximation scheme with arbitrary fields and
eigenvalues of either sign. Their quantization cost depends
polynomially on the eigenvalue magnitudes at fixed rank.
The bound also grows as a power of the inverse error.
Part 2 of Theorem~\ref{thm:main} requires positivity,
permits general state lists, and has polynomial dependence on
the bit lengths of the magnitudes and the requested precision.
Part 1 allows a full-rank signed residual.

Koehler, Lee and Risteski \cite[Theorem~1.1]{klr}
already give randomized approximate counting and approximate sampling
for an important overlapping case. For signs add $I/4$ to $M$, a
constant shift of the energy. With their $c=2$, at most
$r_0+16b^2$ eigenvalues of the shifted matrix can exceed $1/2$.
Its sum of negative eigenvalue magnitudes is at most $4b^2$.
Indeed the negative eigenvalues of $M$ have squared sum at most $b^2$,
and $(x-1/4)_+\le4x^2$ for $x\ge0$.
The eigenvalue estimates follow from the variational principle
applied to $M-P$ and a positive perturbation of rank at most $r_0$.
Thus their bound is polynomial for sign models of polynomial
matrix magnitude, in their computational model. Their running time
contains a power of the operator norm. Our count is deterministic,
the samples are exact, and even the positive directions of exponential
magnitude cost only polynomial bit time. Their Theorem~1.2
gives a sampling hardness result for a single large negative direction.

Our treatment of the positive modes uses the Gaussian integration
of \cite[Section~2.2.1]{klr} together with geometry from fixed-rank
convex binary optimization \cite{zonotope}. Enumerating candidate
maximizers alone does not count near-optimal states.
Section~\ref{sec:remove} uses the candidates as centers of
neighborhoods covering the important Gaussian mass, including
the contribution of exponentially many other configurations.
Even when $J=0$, replacing a grid extending across the full
range of the means by these neighborhoods changes the precision
and magnitude dependence.

The growing collection of disjoint cliques with interactions of order
the reciprocal of the clique size in critical-window hardness
results \cite{critical} incurs a constant squared Frobenius cost
per clique. A spectral bound alone would not exclude it. The random generation step is a form of the classical
self-reduction of Jerrum, Valiant and Vazirani \cite{jvv,perfect}.
We include the bit-level details to cover arbitrary log weights.

\clearpage
\subsection{Technical overview}
Two different quantities could make the count expensive. A large
positive direction can move the Gaussian means exponentially far
apart. A signed residual can couple many sites even when its total
squared mass is small. We use a geometric reduction for the first
problem and a moment expansion for the second. The proof develops
the residual algorithm first. The following diagram gives the
order of computation.

\begin{center}
\setlength{\fboxsep}{8pt}
\fcolorbox{ink}{ink!3}{\begin{minipage}{.92\linewidth}
\centering\small
\textbf{From the interaction matrix to a sample}\\[4pt]
$\underset{\text{\S9, if needed}}{\text{Recover the diagonal}}
\ \longrightarrow\
\underset{\text{\S5.1}}{\text{Split the spectrum}}
\ \longrightarrow\
\underset{\text{\S\S5.2--5.3}}{\text{Localize the grid}}$\\[3pt]
$\big\downarrow\quad\text{one residual count per grid point}$\\[3pt]
$\underset{\text{\S2}}{\text{Center the site laws}}
\ \longrightarrow\
\underset{\text{\S\S3--4}}{\text{Evaluate moments}}
\ \longrightarrow\
\underset{\text{\S6, via conditional counts}}{\text{Sample exactly}}$
\end{minipage}}
\end{center}

\noindent\textbf{1. Recover a usable diagonal.}
If the promise covers only pairs of distinct sites, two disjoint
reference sets predict each missing diagonal block. A leverage
bound controls all but at most $16r_0^2$ sites. Guess those sites
and the partition, test the resulting matrix, and condition on
the exceptional labels. This produces a full promise with budget
$10b$. The reference sets can still use the exceptional sites
because reconstruction precedes conditioning.

\medskip\noindent\textbf{2. Isolate positive directions.}
Rational Jacobi rotations expose a bounded number of positive
modes. Conditioning on at most $16B^2$ further sites lets us
move the remaining diagonal into the fields. The signed residual
$J$ now satisfies $\|J\|_F\le B$ and $\lambda_{\max}(J)\le3/4$.

\medskip\noindent\textbf{3. Count near candidate means.}
The positive modes turn the count into a Gaussian mixture.
Maximizers of sitewise affine scores locate centers close to
every configuration of appreciable weight. Poisson summation
controls a single lattice uniformly in its offset from each mean.
Only the union of small cubes needs to be visited.

\medskip\noindent\textbf{4. Remove the shifted fields.}
At a lattice point, an entropy minimization with a one-sided
spectral margin supplies independent centered laws. Relative
smoothness gives an efficient iteration even for large fields.
We retain the explicit normalization and count the centered
quadratic interaction under these laws.

\medskip\noindent\textbf{5. Expand only what matters.}
Replacing a centered law by a Gaussian of matching covariance
cancels the constant, linear and quadratic terms in the difference. Sequential complex
radii charge each interaction once as sites enter a support.
A second choice of radii bounds the remainder. After Gaussian
integration, rotating the remaining quadratic and convolving
one-site moments avoids a joint enumeration of large alphabets.

\medskip\noindent\textbf{6. Convert counts to exact draws.}
Approximate conditional counts give a rational proposal. A small
uniform component preserves a lower bound even on rare labels.
A final rejection step compares random bits to progressively
tighter enclosures of the acceptance probability.

\section{Centering under a one-sided spectral margin}\label{sec:center}
For now assume $\lambda_{\max}(J)\le1-\delta$ with fixed
$0<\delta\le1$. In the last reduction it suffices to take
$\delta=1/4$. Write $q=(q_i)$ for a tuple of probability laws
on the site alphabets, $m_i=\E_{q_i}s_i$, and
$\varphi(q)=\sum_{i,a}q_i(a)\log q_i(a)$.
Define
\[
 f(q)=\varphi(q)-\sum_i \E_{q_i}h_i-\tfrac12 m^\top Jm .
\]

\begin{lemma}\label{lem:center}
The minimizer $q^*$ is unique, is positive on every site, and
satisfies
\begin{equation}\label{eq:qstar}
 q_i^*(a)\propto \exp\{h_i(a)+s_i(a)^\top (Jm^*)_i\}.
\end{equation}
Put $P_i$ equal to the law of $s_i-m_i^*$ under $q_i^*$. Then
\begin{align}
 \log Z &= L(q^*)+\log\cP(P),\label{eq:normal}\\
 \cP(P)&=\E\exp(X^\top JX/2),\qquad X_i\sim P_i
                       \text{ independently},\nonumber\\
 L(q)&=\sum_i\log\sum_a\exp\{h_i(a)+s_i(a)^\top (Jm)_i\}
                            -m^\top Jm/2.\nonumber
\end{align}
For any integer $p_{\rm ctr}\ge1$ a rational tuple $q$ with
$\sum_i\|q_i-q_i^*\|_1\le2^{-p_{\rm ctr}}$ can be computed in polynomial
time in $p_{\rm ctr}$ and the input length.
\end{lemma}
\begin{proof}
For any tuple $q'$ and positive $q$, write
$D_{\rm KL}(q',q)=\sum_i\KL(q_i'\|q_i)$ and $\Delta m=m'-m$.
Pinsker's inequality gives $\|\Delta m\|^2\le2D_{\rm KL}(q',q)$
since every feature is in the unit ball.
Thus
\[
 \delta D_{\rm KL}(q',q)\le
 f(q')-f(q)-\langle\nabla f(q),q'-q\rangle
 =D_{\rm KL}(q',q)-\tfrac12\Delta m^\top J\Delta m
 \le(1+b)D_{\rm KL}(q',q).
\]
The negative entropy term has infinite inward descent on the
boundary. Existence, uniqueness and \eqref{eq:qstar} follow.
Expanding the quadratic around $m^*$ proves \eqref{eq:normal}.

Start at each site's ordinary softmax of $h_i$ and iterate
\[
 q_i^+(a)\propto q_i(a)^{1-\eta}
       \exp\{\eta(h_i(a)+s_i(a)^\top (Jm)_i)\},\qquad
 \eta=(1+b)^{-1}.
\]

This is the relative-smoothness update \cite{lu}. Indeed
\[
 D_{\rm KL}(q^*,q^+)=D_{\rm KL}(q^*,q)-D_{\rm KL}(q^+,q)
             +\eta\langle\nabla f(q),q^*-q^+\rangle
 \le(1-\eta\delta) D_{\rm KL}(q^*,q),
\]
where the omitted term is $\eta(f(q^*)-f(q^+))\le0$.
Initially $D_{\rm KL}\le2\sqrt n\,\|Jm^*\|\le2bn$ by
\eqref{eq:qstar}. As $\sum_i\|q_i-q_i^*\|_1\le\sqrt{2nD_{\rm KL}}$,
$O_{b,\delta}(p_{\rm ctr}+\log(2n))$ iterations suffice with one extra
accuracy bit.

For implementation keep offsets $v_i$ with logits
$h_i(a)+s_i(a)^\top v_i$, beginning at zero. The update is
$v^+=(1-\eta)v+\eta Jm(v)$. Its Lipschitz constant in Euclidean
norm is at most $1+b$, since the derivative of each local mean is
a feature covariance with norm at most one. Offsets have norm
at most $b\sqrt n$ along the exact iterations. Final probability
errors summed in $\ell_1$ are at most $2\sqrt n$ times the offset
error by the softmax derivative. Hence $O_{b,\delta}(p_{\rm ctr}+\log(2n))$
guard bits plus the bits needed to sum the explicit lists suffice
by the geometric error recurrence. Subtract the largest logit and
drop exponentials smaller than the requested absolute tolerance
divided by the list length. All remaining exponentials have
arguments of polynomial magnitude. Round to a rational simplex
point by rounding nonnegative unnormalized entries and dividing
by their sum. These steps take polynomial bit time, including
when input log weights have exponentially large magnitude.
\end{proof}

We can use rational $q$ throughout the counting algorithm.
If the sum of site errors is $\eta_0$, then $L$ changes by at
most $2b\sqrt n\,\eta_0$ by Cauchy--Schwarz.
Recenter each site at its new exact mean and use its new
probability law. In the exponential in \eqref{eq:normal},
$\|X\|\le2\sqrt n$ bounds the energy by $2bn$ in magnitude,
and its change at a fixed state by $2b\sqrt n\,\eta_0$.
The joint probability $\ell_1$ error is at most $\eta_0$ by a
product telescoping sum. Both centered expectations are at least
one by Jensen and the zero diagonal blocks. Thus the change of
$\log\cP$ is at most $(1+2b\sqrt n)e^{2bn}\eta_0$.
Taking $p_{\rm ctr}=O_b(n+\log(1/\epsilon))$ allows the total effect
to be below $\epsilon/8$. Evaluate $L$ to the same tolerance
using shifted log-sum-exp. Henceforth $P_i$ denote these rational
centered laws, including possible zero probabilities.

\section{A uniform derivative bound}
Call a centered law on a Euclidean space unit-subgaussian if
$\E e^{v^\top X}\le e^{\|v\|^2/2}$ for every real vector $v$.
For the $P_i$ this follows from Hoeffding's lemma since the
uncentered projection lies in $[-\|v\|,\|v\|]$. Its covariance
$D_i$ satisfies $0\preceq D_i\preceq I$. Write $G_i=N(0,D_i)$,
allowing singular covariance. These Gaussians and all mixtures
$(1-t)G_i+tP_i$, $0\le t\le1$, are unit-subgaussian.

\begin{lemma}[Gaussian comparison]\label{lem:comparison}
Suppose $X_i$ are independent unit-subgaussian vectors and $K$
is symmetric with zero diagonal blocks and
$\lambda_{\max}(K)\le1-\alpha$ for $0<\alpha\le1$. Then
\[
 \E e^{X^\top KX/2}
 \le\det(I-K)^{-1/2}
 \le \exp\big(\|K\|_F^2/(4\alpha)\big).
\]
\end{lemma}
\begin{proof}
Replace the sites successively by independent standard Gaussian
vectors. Each replacement increases the integral weakly since
the conditional exponent is affine. The Gaussian integral gives
the determinant. Finally $\tr K=0$ and
$-\log(1-x)-x\le x^2/(2\alpha)$ for $x\le1-\alpha$.
\end{proof}

\paragraph{Where prior extrapolation suffices.}
It is useful to isolate a regime admitting another approach.
If $L_1=\max_i\sum_j\|J_{ij}\|_{\op}$ is bounded, the
centering above enables an application of Yin and Zhang
\cite[Theorem~3 and Lemma~7]{yz} in their arithmetic model.
Indeed $f(t)=\E\exp(tX^\top JX/2)$ is bounded by a constant
throughout a fixed complex neighborhood of $[0,1]$ by
Lemma~\ref{lem:comparison} applied to $(\Re t)J$.
For each pair let $c_{ij}$ be the maximum of zero and of
$x_i^\top J_{ij}x_j$ over the finite centered lists. Thus
$0\le c_{ij}\le4\|J_{ij}\|_{\op}$. For small real $t\ge0$ use
\[
 \Psi_{ij}(x_i,x_j)=\exp\{t(x_i^\top J_{ij}x_j-c_{ij})\}.
\]
The tables are at most one, and the sum in a row of the maximum
defects $1-\Psi_{ij}$ is at most $8tL_1$. On a fixed interval
this is at most $1/200$. For evaluation tolerance $\zeta\le1$,
rational approximations from below with relative error at most
$\zeta/(1000n^2)$ per entry preserve their $1/100$ condition
and alter the product by relative error at most $\zeta/1000$.
Restore the known log shift $t\sum_{i<j}c_{ij}$. Relative
accuracy gives absolute accuracy after adjustment by a constant
using the uniform bound. Their extrapolation lemma then estimates
$f(1)\ge1$. Thus allowing nonzero fields in a diffuse model alone
would understate what previous methods combined with centering
can accomplish.

The row condition does not follow even after subtracting
any fixed-rank matrix. Let $n$ be of the form $2^{4j}$ for positive integer $j$,
$m=\sqrt n$, and let $H$ be $m$ orthogonal sign rows of a
Hadamard matrix of order $n$. Form the symmetric bipartite
interaction with rectangular block $H/\sqrt{mn}$.
Its Frobenius norm is $\sqrt2$ and operator norm $1/\sqrt m$.
For any correction of rank $k<m$, take a linear combination
of $k+1$ rows annihilating the corresponding correction rows,
with coefficients $\alpha$ of $\ell_1$ norm one. In the
unscaled sign matrix the combined row has entries of magnitude
at most one and squared norm $n\|\alpha\|^2\ge n/(k+1)$.
Its absolute sum is at least as large. Thus some corrected row
has absolute sum at least $\sqrt{n/m}/(k+1)$.
This example separates the hypotheses of the direct route,
without precluding other ways to use those methods.

\paragraph{Site interpolation.}
Let $L$ be a set of sites that we interpolate and leave all
others at $P_i$. Put
\begin{equation}\label{eq:poly}
 Z_L(t)=\int e^{X^\top JX/2}
   \prod_{i\in L} d((1-t)G_i+tP_i)
   \prod_{i\notin L}dP_i .
\end{equation}
This polynomial has $Z_L(1)=\cP(P)$. Its $r$th derivative
divided by $r!$ is the sum over $S\subseteq L$, $|S|=r$,
of integrals $A_S(t)$ in which the measure at every $i\in S$
is replaced by $P_i-G_i$. All other measures remain positive.

\begin{lemma}[Dilation of a set of sites]\label{lem:dilate}
Normalize the edge masses and row masses by
\[
 a_{ij}=\|J_{ij}\|_F^2/b^2,\qquad w_i=\sum_j a_{ij},
 \qquad \sum_i w_i\le1 .
\]
Remove isolated sites. Fix $\gamma=(\delta/(8b))^2$.
For $S\subseteq L$ of size $r\ge1$, let $x_i\ge0$ vanish outside $S$.
Suppose
\begin{equation}\label{eq:dilcost}
 \sum_{i\in S}w_i\le\gamma,\qquad
 \sum_i w_i x_i+\sum_{j<i}a_{ij}x_i x_j\le\gamma .
\end{equation}
Then for $0\le t\le1$ and $C=\exp((b+1)^2/(2\delta))$,
\begin{equation}\label{eq:derivative}
 |A_S(t)|\le C2^r\prod_{i\in S}(1+x_i)^{-3/2}.
\end{equation}
\end{lemma}
\begin{proof}
In the integrand multiply $X_i$ by a separate complex number $z_i$
with $|z_i|\le\sqrt{1+x_i}$ for $i\in S$, and set $z_i=1$ off $S$.
The real part of the exponent uses the symmetric matrix
$K_{ij}=\Re(z_i z_j)J_{ij}$.
Compare $K$ with the principal matrix on $S^c$ padded by zeros.
Their squared Frobenius distance is at most
\[
 b^2\sum_{i\in S\ {\rm or}\ j\in S}a_{ij}(1+x_i)(1+x_j)
 \le 2b^2\Big(\sum_{i\in S}w_i+\sum_i w_i x_i+
             \sum_{j<i}a_{ij}x_i x_j\Big)\le4b^2\gamma .
\]
This comparison accounts even for phases of modulus one. In particular
$\lambda_{\max}(K)\le1-\delta/2$ and $\|K\|_F\le b+1$.
Bounding the variation of each signed measure by $P_i+G_i$
costs $2^r$. Lemma~\ref{lem:comparison} bounds the absolute integral
on the polydisc by $C2^r$.

The dilated integral is holomorphic on a neighborhood of the polydisc.
There is strict slack in the eigenvalue estimate. Even on a slightly
larger polydisc, $\exp((1-\delta/2)\|X\|^2/2)$ dominates the
integrand in absolute value and is integrable under the finite Gaussian
and bounded mixtures. At $z_i=0$ the coefficients of degrees zero,
one and two in that variable vanish. Indeed they integrate
polynomials of the corresponding degrees in $X_i$ against $P_i-G_i$.
The integral divided by $\prod_{i\in S}z_i^3$ is holomorphic.
Apply the maximum modulus principle on each circle successively and
evaluate the quotient at all $z_i=1$. This proves \eqref{eq:derivative}.
\end{proof}

\section{Sequential radii and deterministic enumeration}\label{sec:trunc}
The obstruction to using row masses as independent budgets is the
quadratic term in \eqref{eq:dilcost}. For instance, on a matching,
a selected pair could spend the same edge mass twice. We use two
different choices of radii. The first makes the two-thirds powers
summable over all supports. The second makes the largest individual
term small. Neither estimate alone is enough.

Increase $C$ to a fixed rational upper bound. Take
$\xi=\epsilon/100$, $R=\lceil\log_2(C/\xi)\rceil$ and a fixed
rational $0<\theta\le\gamma$ to be specified below. Leave the
heavy sites $T=\{i:w_i>\theta/R\}$ at their true laws and set
$L=[n]\setminus T$. Thus $|T|\le R/\theta$. For $1\le r\le R$,
the first inequality of \eqref{eq:dilcost} holds for every
$r$-element subset $S$ of $L$.

\begin{lemma}[A sequential majorant]\label{lem:sequential}
For each fixed target size $r$, visit the light sites in index order.
Compute a candidate $u_i$ as the largest power of two at most
$\gamma/(r \ell_i)$, allowing negative powers, where
\begin{equation}\label{eq:price}
 \ell_i=w_i+\sum_{j<i}a_{ij}x_j .
\end{equation}
Set $x_i=u_i$ on $S$ and $x_i=0$ otherwise. Put
\[
 B_S=C2^r\prod_{i\in S}(1+x_i)^{-3/2},\qquad
 K_0=32/\gamma.
\]
Then $|A_S(t)|\le B_S$ and
\begin{equation}\label{eq:quasi}
 \sum_{\substack{S\subseteq L\\|S|=r}} B_S^{2/3}
 \le C^{2/3}2^{2r/3}K_0^r.
\end{equation}
The same bound holds for the partial products with the same prefactor
at prefixes ending with the $k$th selected site for any fixed $k\le r$.
\end{lemma}
\begin{proof}
Each selected site pays $\ell_i x_i\le\gamma/r$, proving the second
part of \eqref{eq:dilcost}. Also along any prefix with at most $r$
selections,
\[
 \sum_{\text{visited }i} \ell_i\le1+\sum_j w_j x_j\le1+\gamma .
\]
Consider solely for analysis the sequential experiment that selects
each visited site with conditional probability $\gamma/(\gamma+u_i)$.
It stops after the $r$th selection or when the list ends. The cost
in negative log probability of all skipped sites along a prefix is at most
\[
 \sum_{\text{skipped }i}\log(1+\gamma/u_i)
 \le\sum_{\text{skipped }i}2r \ell_i\le 2r(1+\gamma)\le3r ,
\]
where the last inequality uses $\gamma=(\delta/(8b))^2\le1/64$.
A specified prefix through the $k$th selection therefore has probability
at least $e^{-3r}\gamma^k\prod_{i\text{ selected}}(1+x_i)^{-1}$
since $\gamma/(\gamma+u_i)\ge\gamma/(1+u_i)$ for $\gamma\le1$.
The leading factor is at least $K_0^{-r}$.
For a fixed $k$ these events are disjoint, including prefixes of
different lengths. Sum their probabilities. The case $k=r$ is
\eqref{eq:quasi}. No randomness enters the counting algorithm.
\end{proof}

\paragraph{The remainder.}
On every $S$ we may also take $x_i=\gamma/\sqrt\theta$ for all
$i\in S$ and zero elsewhere. The cost is at most
$\gamma\sqrt\theta+\gamma^2/2\le\gamma$ since $\sum_{i\in S}w_i\le\theta$.
Using the resulting maximum for one third of the power and
Lemma~\ref{lem:sequential} for the other two thirds gives
\[
 \sum_{\substack{S\subseteq L\\|S|=r}} |A_S(t)|
 \le C\left(\frac{2K_0}{\sqrt{1+\gamma/\sqrt\theta}}\right)^r
 \le C2^{-r}.
\]
For example take $\theta=(\gamma/(4K_0)^2)^2$. The scaled selection
probabilities above make this threshold polynomial in $\gamma$.
Taylor's theorem on
the real interval $[0,1]$ gives
\[
 \left|Z_L(1)-\sum_{r=0}^{R-1}\sum_{\substack{S\subseteq L\\|S|=r}}
 A_S(0)\right|\le C2^{-R}\le\xi .
\]
The empty support contributes $Z_L(0)$ and orders larger than $|L|$
vanish.

\paragraph{Search and bit lengths.}
Choose an integer $\mathfrak A\ge1$ bounding the sum of the right sides in
\eqref{eq:quasi} for $1\le r<R$, with $\mathfrak A=\exp(O_{b,\delta}(R))$.
Retain the empty support and only nonempty supports with
$B_S\ge z=(\xi/\mathfrak A)^3$. The discarded terms have total absolute value
at most $z^{1/3}\mathfrak A=\xi$. At most $1+\mathfrak A z^{-2/3}$ supports survive.
For each target $r$, enumerate increasing lists, pruning a prefix
when its partial product including $C2^r$ falls below $z$.
Further factors are at most one. At each depth the prefix form
of \eqref{eq:quasi} bounds the number of surviving prefixes by
$\mathfrak A z^{-2/3}$. Each tries at most $n$ children. The empty prefix
is processed once per target size.

All comparisons can use $B_S^2$ and rational arithmetic. Each
$\ell_i$ is a sum of original rationals times dyadics, with
$w_i\le \ell_i\le1+\gamma$ on the prefixes. Hence $u_i$ has polynomial
bit length, by the input bit lengths of $w_i$ and the bounds
$\gamma/[2r(1+\gamma)]\le u_i\le\gamma/(r w_i)$.
Inductively the sums have polynomial bit lengths too, since their
denominators divide a common input denominator times one common
power of two. The number of explored nodes is polynomial in input
length and $1/\epsilon$.

\subsection{Evaluation with large alphabets}
For a retained $S$, expand its $r$ signed measures, producing
$2^r$ ordinary integrals. In each, the set $U$ of sites using
their true centered finite laws lies between $T$ and $T\cup S$.
On $V=[n]\setminus U$ use the block Gaussian covariance
$D_V=\blkdiag(D_i:i\in V)$.
All integrals have the form
\begin{align}
 &\det(I-D_VJ_{VV})^{-1/2}
       \E_{P_U}\exp\big(X_U^\top K_U X_U/2\big),\label{eq:evaluate}\\
 &K_U=J_{UU}+J_{UV}(I-D_VJ_{VV})^{-1}D_VJ_{VU}.\nonumber
\end{align}

This is Gaussian completion of the square. It also holds for
singular covariances since the middle product equals
\[
 D_V^{1/2}(I-D_V^{1/2}J_{VV}D_V^{1/2})^{-1}D_V^{1/2}.
\]
The inverse has norm at most $1/\delta$ before the two factors
of $D_V^{1/2}$. The determinant factor is bounded by
$\exp(b^2/(4\delta))$ by Lemma~\ref{lem:comparison}.
Every matrix inside the determinant or rational inverse in
\eqref{eq:evaluate} has rational entries of polynomial bit length.
Exact determinants and linear solves have polynomial cost by
ordinary rational elimination and the minor bounds on intermediate
bit lengths.

A direct state enumeration would suffice for bounded alphabet sizes.
A direct expansion in components of $X_U$ would suffice for bounded
feature dimensions. We allow both parameters to grow. Put
$m=|U|=O_{b,\delta}(R)$ and $d_U=md$. The empty case is immediate.
By the matrix product norm inequalities and the resolvent bound,
\[
 \|K_U\|_F\le b+b^2/\delta=:B_0,\qquad \|X_U\|^2\le4m .
\]
The Frobenius bound controls how many monomials of a rotated quadratic
are important.

\begin{lemma}[Enumeration in growing dimension]\label{lem:forms}
Given a rational symmetric $d_U$-dimensional matrix $K$ of fixed
Frobenius bound $B_0$, and $m$ independent finite vectors with
explicit rational laws, concatenated as $X$ with $\|X\|^2\le4m$,
the expectation of $\exp(X^\top KX/2)$ is computable to additive
error $2^{-s}$ in time $\exp(O_{B_0}(m+s))$ times a polynomial
in the input length.
\end{lemma}
\begin{proof}
First approximate $K$ by $Q\diag(\lambda_i)Q^\top$ within
Frobenius distance $\eta=2^{-O_{B_0}(s+m)}$ with $Q$ exactly
orthogonal and rational, $\lambda_i$ rational and
$\sum_i\lambda_i^2\le B_0^2$. The quadratic in the exponent changes
by at most $2m\eta$. The exponential error is at most
$2m\eta e^{2m B_0}$, which we require to be at most $2^{-s-1}$.

Here are bit details for this approximation. While the off-diagonal
Frobenius norm exceeds $\eta$, choose the largest off-diagonal entry
in magnitude, say $a$, with $|a|\ge\eta/d_U$. Conjugate by a plane
rotation with cosine $(1-t^2)/(1+t^2)$ and sine $2t/(1+t^2)$.
On $[0,1]$ the transformed entry goes from $a$ to $-a$ and its
derivative is bounded by $8 B_0$ by differentiation of the rotation.
Bisection gives a dyadic $t$ reducing its magnitude to at most
$|a|/2$ in $O(\log(2+B_0 d_U/\eta))$ steps. Other off-diagonal
squares outside this symmetric pair have unchanged total. Thus the
squared off-diagonal norm decreases by at least a $1/d_U^2$ fraction
per rotation. Polynomially many rotations suffice. Each adds at most
twice the bit length of a rotation denominator to the common
denominator length. The matrix norms and orthogonality control the
numerators. Keep the resulting diagonal and ordered product of
rotations. This gives the stated approximation in polynomial bit time.

Take a rational constant $\beta=\max(1,2B_0)$ and put
$a_i=|\lambda_i|/\beta$, $Y=Q^\top X$. Retain precisely the multiindices
$k\in\mathbb N_0^{d_U}$ with $\prod_i a_i^{k_i}\ge z$, where $z$ is a
dyadic of order $2^{-O_{B_0}(s+m)}$ and $0^0=1$. In the expansion
\[
 \exp\!\left(\tfrac12\sum_i\lambda_iY_i^2\right)
 =\sum_k\prod_i\frac{(\lambda_i/2)^{k_i}Y_i^{2k_i}}{k_i!}
\]
the absolute discarded sum is bounded pointwise by
$z\exp(\beta\|Y\|^2/2)\le z e^{2\beta m}$. Choose $z$ so this is at most
$2^{-s-1}$. Every retained index has total degree
$|k|\le\log_2(1/z)$ because $a_i\le1/2$. The number retained is at most
\[
 z^{-2}\sum_k\prod_i a_i^{2k_i}
 =z^{-2}\prod_i(1-a_i^2)^{-1}
 \le z^{-2}\exp(2\sum_i a_i^2)\le z^{-2}e^{1/2}.
\]
Generate each as a nondecreasing list of coordinate indices, pruning
when the product is too small. Every surviving prefix is itself
retained and tries at most $d_U$ children.

To evaluate a retained moment, express $Y$ as a sum of independent
contributions from the $m$ sites. For the coordinates with $k_i>0$,
compute each site's mixed moments of orders $0\le l_i\le2k_i$ by
summing over its own state list. Divide each moment by $\prod_i l_i!$.
Multiply the resulting arrays by truncated polynomial convolution,
discarding exponents above $2k_i$ in each coordinate. Independence
and the multinomial formula give the desired joint moment as the
coefficient at $2k$ times $\prod_i(2k_i)!$. The array size is at most
$\prod_i(1+2k_i)\le3^{|k|}$. All intermediate rationals have polynomial
bit length. A common denominator can use the product of the rational
input and rotation denominators to a power polynomial in $m+|k|$,
together with powers of $(2|k|)!$. The logarithm of the number
of summands and the magnitudes of the powers also require only
polynomially many bits. This proves the lemma.
\end{proof}

Apply Lemma~\ref{lem:forms} to each expectation in
\eqref{eq:evaluate}. Compute the inverse square root by rational
bisection. The logarithms of the number of terms and their
magnitudes are $O_{b,\delta}(R)$ from above. Round each factor to
a common dyadic precision before summing products. The combined
absolute evaluation error can be made at most $\xi$ using
\[
 s=O_{b,\delta}(R)=O_{b,\delta}(\log(2/\epsilon))
\]
fractional bits. Only this precision enters the exponential cost of
Lemma~\ref{lem:forms}. The centering precision $p_{\rm ctr}$ of
Section~\ref{sec:center} affects the rational input lengths and
hence only the polynomial factor.

We have approximated $\cP(P)\ge1$ to absolute error at most
$3\xi$. Computing its logarithm, using \eqref{eq:normal}
and the centering tolerance, proves the deterministic assertion of
Theorem~\ref{thm:main} for $M=J$ under the spectral margin.
The support search, polynomial expansions and algebraic operations
use polynomial time since $\exp(O_{b,\delta}(R))$ is polynomial
in $1/\epsilon$. This covers even $\log(1/\epsilon)$ larger than
$n$ without a separate branch.

\paragraph{Cost at the margin used below.}
Write $B$ for the residual bound in place of $b$ and take
$\delta=1/4$. One can use $C=2^{\lceil 3(B+1)^2\rceil}$,
so $R=O(B^2+u)$ even after constant rescaling of the tolerance.
We have $\gamma^{-1},K_0=O(B^2)$ and $\theta^{-1}=O(B^{12})$.
Take $\mathfrak A=\lceil C(4K_0)^R\rceil$, which bounds the
geometric sum in \eqref{eq:quasi}. Define
\[
 m_*=\lceil(1+\theta^{-1})R\rceil,\qquad
 T_* =2^R(1+\mathfrak A^3/\xi^2).
\]
Then $m\le m_*$ and there are at most $T_*$ signed terms.
The logarithm of $T_*$ is $O(R\log(2B))$, which also bounds
the logarithm of the number of surviving prefixes.
The determinant factor and expectation have magnitudes at most
$e^{B^2}$ and $e^{2B_0m_*}$, respectively, with $B_0=B+4B^2$.
For instance, take
\[
 s=\big\lceil\log_2(8T_*/\xi)+2B^2+4B_0m_*\big\rceil .
\]
An error of at most $2^{-s}$ in each factor then costs at most
$\xi/T_*$ per product, including the product of the errors.
One may round the two summands inside the ceiling up separately.
In Lemma~\ref{lem:forms} use $\eta=z=2^{-h_*}$, where
$h_*=\lceil s+2+3\beta m_*\rceil$, $\beta=2B_0$.
Both errors in that proof are at most $2^{-s-1}$.
There are at most $e^{1/2}4^{h_*}$ indices and at most $9^{h_*}$
entry pairs per convolution. Thus even direct convolution has
cost $2^{O(B^{14}R)}$ times a polynomial of absolute degree in
the bit length. The rational solves, rotation bit lengths and
centering iterations contribute only polynomial factors in
$B$, $R$ and the input length, absorbed in this bound.

\section{Positive modes of arbitrary strength}\label{sec:remove}
The next reduction has two parts. An algebraic step produces
a bounded residual with a spectral margin. A geometric step
removes the dependence of the grid size on the magnitudes of
all remaining modes. Only the geometric step is needed when the
positive factors and a suitable residual are already available.

\subsection{Obtaining the factors from the input}
There is a polynomial-time rational decomposition
\begin{equation}\label{eq:spike}
 M=A+U C^{-1}U^\top,\qquad \|A\|_F\le B,\quad
 \lambda_{\max}(A)\le1/2,
\end{equation}
where $B=b+1$, $U$ has a bounded number $k$ of columns,
and $C$ is diagonal with $1\le C_{jj}<4$. The entries of $U$
can be large. To see this, first handle a positive semidefinite
$M$ of rank at most $r_0$ by ordinary exact symmetric elimination.
At a positive pivot $\omega$ subtract the outer product of the
corresponding column divided by $\omega$. The remainder is positive
semidefinite of rank one less. If every diagonal entry is zero
the matrix vanishes. The result is \eqref{eq:spike} with $A=0$.
Each denominator $\omega$ can be put in $[1,4)$ by multiplying
the column by a power of two and the denominator by its square.

Otherwise use the rational rotations of Lemma~\ref{lem:forms}
to produce $\widetilde M=Q\diag(\lambda_j)Q^\top$ with
$\|M-\widetilde M\|_F\le1/8$. For this step use any rational
upper bound $H\ge\max(1,\|M\|_F)$ of polynomial bit length.
There are $O((nd)^2\log(2H))$ rotations, each with parameter
bit length $O(\log(2Hnd))$. Hence this still takes polynomial bit
time. Keep the union of the largest $r_0$ strictly positive
eigenvalues (all if fewer) and every $\lambda_j>3/8$, counting
each index once. Use column $Q_{:,j}$ and denominator $1/\lambda_j$,
rescaled as before. Even a very small retained eigenvalue has a
reciprocal of polynomial bit length since it is a nonzero rational
of polynomial bit length.

The sum of squares of all negative eigenvalues of $\widetilde M$
and all positive ones beyond its largest $r_0$ is at most
$(b+1/8)^2$. In fact, in a basis ordered by decreasing eigenvalues
of $\widetilde M$, a rank-$r_0$ positive matrix increases each
ordered eigenvalue of the residual by at most $r_0$ places,
by the min--max principle. Thus each positive eigenvalue beyond
the first $r_0$ is bounded by the corresponding earlier eigenvalue
of $\widetilde M-P$, and the negative eigenvalues can only become
more negative on subtracting $P$. Use $\|\widetilde M-P\|_F\le b+1/8$.
Consequently $k\le r_0+(8/3)^2(b+1/8)^2$.
Every omitted eigenvalue belongs to the squared tail just bounded,
and none exceeds $3/8$. Adding back $M-\widetilde M$ therefore
gives $\|A\|_F\le b+1/4\le B$ and
$\lambda_{\max}(A)\le 3/8+1/8$. Keeping the leading positive
eigenvalues even below the cutoff makes $B$ independent of $r_0$.

Fix all sites at which $\|A_{ii}\|_F>1/4$, summing over the
possible assignments. There are at most $16B^2$ such sites.
The residual on the remaining sites is principal. Absorb its
diagonal energies in the log weights, leaving a zero-block-diagonal
$J$ with $\|J\|_F\le B$, $\lambda_{\max}(J)\le3/4$.
Interactions with fixed sites contribute constants and field
shifts, also for the positive part by expanding its square.
Keep the positive columns restricted to the remaining rows.
The earlier algorithm now applies to $J$ with bound $B$ and
$\delta=1/4$, for any rational shifts of the fields.
All these steps take polynomial bit time. If all sites are fixed,
the sum is direct.

\subsection{Where the Gaussian mass can be}
Write $u_i(a_i)=U_{i,:}^\top s_i(a_i)$ using block rows,
$y(a)=\sum_i u_i(a_i)$, $\mu_a=C^{-1}y(a)$ and
$\|z\|_C^2=z^\top C z$. After the preceding reduction the
energy up to a fixed constant is
\[
 E(a)=h(a)+R(a)+\tfrac12\|\mu_a\|_C^2,\qquad
 h(a)=\sum_i h_i(a_i),\quad R(a)=\tfrac12s(a)^\top Js(a).
\]
Here $|R(a)|\le Bn/2$, with $n$ an upper bound on the number
of remaining sites. When $k=0$ use the residual algorithm directly.
Otherwise let $Z_0(z)$ be the residual count with fields
$h_i(a_i)+z^\top u_i(a_i)$, and set
\[
 W(z)=\frac{\det(C)^{1/2}}{(2\pi)^{k/2}}
      e^{-\|z\|_C^2/2}Z_0(z).
\]
By completing squares $W(z)=\sum_a e^{E(a)}\phi_C(z-\mu_a)$,
where $\phi_C$ is the density of $N(0,C^{-1})$. Thus
$\int W=Z$. The means may be exponentially far apart.

\begin{lemma}[Localization by linear maximizers]\label{lem:cover}
One can construct a list $\mathcal D$ of configurations in
polynomial bit time such that for every $a$ there is $c\in\mathcal D$
with
\[
 \tfrac12\|\mu_c-\mu_a\|_C^2
 \le \max_x E(x)-E(a)+Bn .
\]
\end{lemma}
\begin{proof}
In $\R^k$ form all proper hyperplanes comparing pairs of affine
scores $h_i(d)+z^\top u_i(d)$ at the same site $i$.
For each full-dimensional cell, put in $\mathcal D$ a choice
of maximizing label at every site. Break ties of identical
functions in a fixed order. There are at most
$\sum_{j=0}^k\binom{m}{j}$ such cells for $m$ hyperplanes, by
induction when inserting one hyperplane and restricting earlier
ones to it. Enumerate incrementally, keeping exactly the realizable
strict sign patterns. Strict feasibility can be decided by
maximizing a common slack bounded above by one in a rational
linear program and testing positivity. At each insertion try both
extensions of every surviving pattern. Summing the cell bound over
insertions costs $(1+m)^{O(1+k)}$ feasibility tests, each with
polynomial bit cost of absolute degree.

Choose a cell whose closure contains $z=\mu_a$. Its representative
$c$ maximizes $h(x)+z^\top y(x)$ there by continuity, including
at ties. Expanding gives
\[
 E(c)-E(a)=h(c)-h(a)+z^\top(y(c)-y(a))
       +\tfrac12\|\mu_c-\mu_a\|_C^2+R(c)-R(a).
\]
The terms through the linear comparison have
nonnegative sum, and the last difference is at least $-Bn$.
Use $E(c)\le\max_x E(x)$.
\end{proof}

Fix $\eta=\epsilon/100$. Take
$E_{\rm gap}=\sum_i\lceil\log_2|\cA_i|\rceil+\lceil\log_2(1/\eta)\rceil$.
Configurations with energy below $\max_x E(x)-E_{\rm gap}$ have total mass
at most $\eta Z$, by counting states. Every other configuration
has mean within Euclidean distance $\sqrt{2(E_{\rm gap}+Bn)}$ of a listed
center. The procedure never computes the maximum energy.

\subsection{A grid with uniform accuracy in the means}
Take $\ell=\lceil\log_2(16k/\eta)\rceil$,
$g=\lceil\sqrt\ell\rceil$, $h=1/g$ and $T=2g$.
For any real mean $\mu$ and diagonal precision matrix $C'$ with
entries in $[1/2,4]$, Poisson summation for the Gaussian gives
\begin{align*}
 h^k\sum_{z\in h\mathbb Z^k}\phi_{C'}(z-\mu)
 &=\sum_{v\in\mathbb Z^k}
 e^{-2\pi^2 g^2 v^\top(C')^{-1}v}
 e^{2\pi i g v^\top\mu}.
\end{align*}
For completeness, periodize the Gaussian on a cube of side $h$.
Integration over translates gives the displayed Fourier coefficients
by the one-dimensional Gaussian transform in each coordinate.
The series converges absolutely. With $a=2^{-g^2}\le\eta/(16k)$
the total magnitude of the nonconstant terms is at most
$(1+2a/(1-a))^k-1\le\eta$.
For the original $C$, the grid sum with the factor $h^k$
outside the cube $\|z-\mu\|_\infty\le T$ is at most
$k\sqrt2 e^{-T^2/4}(1+\eta)\le\eta$.
Indeed on the tail of a coordinate, halving that coordinate's
precision dominates the old density after multiplication by
$\sqrt2 e^{-T^2/4}$. Apply the just-proved bound and sum over
coordinates.

Keep the union $\mathcal G$ of grid points in the cubes around
the listed centers of radius $\lceil\sqrt{2(E_{\rm gap}+Bn)}\rceil+T$
in supremum norm. Remove duplicates using integer lattice indices.
Each cube contains only polynomially many points in input length
and $\log(1/\epsilon)$ since $k$ is fixed. Even the indices of
faraway points have polynomial bit length. Every high-energy
component retains grid mass at least $1-2\eta$, and every
component contributes at most $1+\eta$. Thus
\[
 (1-\eta)(1-2\eta) Z
 \le h^k\sum_{z\in\mathcal G} W(z)\le(1+\eta)Z .
\]

Compute each residual $\log Z_0(z)$ to error $\eta$.
Add the quadratic log factor exactly as a rational, allowing
cancellation between large terms. Compute the common log factors
to total error at most $\eta$, then use shifted log-sum-exp for
the grid and for summing the fixed assignments, with error
$\eta$ at each stage. Positive summation is 1-Lipschitz in
the supremum norm of the log terms on taking the log of the sum.
The total log error including the grid approximation is below
$\epsilon$. Elementary functions are computed by range reduction
and convergent series with polynomial bit cost. For example
$\pi$ can be evaluated by the arctangent formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$.
When $A=0$, each residual count is a product of local sums,
so all steps take time polynomial also in $\log(1/\epsilon)$.

To see the stated degrees, there are at most $N^2$ comparisons
in the arrangement and at most $N^{16B^2}$ assignments at the
fixed sites. Each cube has at most
\[
 \big[1+2g(\lceil\sqrt{2(E_{\rm gap}+Bn)}\rceil+2g)\big]^k
\]
lattice points. We have $g^2=O(\log(2k)+u)$,
$E_{\rm gap}=O(N+u)$ and $u=O(N)$. The cube size is
$N^{O(k)}$ when $B\le N$. More generally this bound has
an extra factor $(1+B)^{O(k)}$. Since $k\le nd\le N$, one can
absorb the latter into $2^{O(B^2)}$ if $B>N$.
Every shifted instance has polynomial bit length of absolute
degree. The residual work per point therefore gives the first
bound after Theorem~\ref{thm:main}. In the pure case use $A=0$
and set $B=0$ in localization. There are no fixed sites, $k\le r_0$
and no expansion cost. This proves both counting claims.

\section{Conditioning and perfect sampling}\label{sec:sample}
Fixing any set of sites leaves another instance of
\eqref{eq:profile}, with rational shifted log weights. Indeed taking principal
blocks preserves the positive rank bound and cannot increase
the Frobenius distance to the corresponding positive matrix.
Thus the counting theorem applies to every conditional normalizer.
In particular, differences give approximations to log
probabilities even of rare specified assignments. We detail
the exact random generation argument since a small absolute error
in a tiny conditional probability would otherwise be a problem.

\begin{proof}[Sampling part of Theorem~\ref{thm:main}]
Order the sites and let $p_i$ denote the true conditional vector
at the current prefix. Put $\alpha=1/(16n)$.
For every possible next state approximate the log weight of its
completions within $\alpha$, retaining the fixed energy terms.
Normalizing the estimated logs would give a vector $\widetilde p_i$
with $\widetilde p_i(a)\ge e^{-2\alpha}p_i(a)$ at every state.
Compute a rational probability vector $r_i$ with entrywise
absolute error at most $\alpha/|\cA_i|$ from this vector.
This takes polynomial time by the shifted softmax calculation.
Use the actual proposal
\[
 q_i=(1-\alpha) r_i+\alpha\,\mathrm{Unif}(\cA_i).
\]
Then $q_i(a)\ge(1-\alpha)e^{-2\alpha}p_i(a)$ for every state,
and the proposal has rational entries of polynomial bit length.

Generate the next site exactly from $q_i$ by ordinary rational
sampling and keep the realized factor. The product proposal
$q(a)$ satisfies $q(a)\ge e^{-1/4}p(a)$ at every configuration.
Independently compute a rational $\widehat L$ with
$|\widehat L-\log Z|\le1/4$. Accept the full proposal with
probability
\[
 r(a)=\frac{\exp(E(a)-\widehat L-1/2)}{q(a)}\le1.
\]
The accepted mass at $a$ is a common constant times $p(a)$
and the total acceptance probability is at least $e^{-3/4}$.

For the bit implementation the exponent and proposal mass are
rational with polynomial bit lengths. To compare an independent
uniform binary fraction to $r(a)$, compute enclosures of width
$2^{-j}$ at stage $j$ and read $j$ bits of the uniform fraction.
Conditional on the proposal, the probability of requiring
more than $j$ stages is $O(2^{-j})$, since only points within
$2^{1-j}$ of the fixed threshold can do so.
Enclosures take polynomial time in $j$ and the input length.
If the exponent is sufficiently negative given $j$ and the
bit length of the denominator of $q(a)$, use a zero lower
bound and $2^{-j}$ upper bound. Otherwise the exponent has
polynomial magnitude and range reduction suffices.
Exact rational choices also have polynomial expected cost,
using common integer denominators and rejection of excess
binary strings. Restart independently on rejection.

Each attempt uses only polynomially many conditional counts with
$u=O(\log(2n))$. Their bit lengths grow at most polynomially
by summing the original rational interactions at the fixed sites.
The geometric tail of the comparison depth has all fixed moments
bounded, and the expected number of attempts is bounded by
$e^{3/4}$. Substitution in the general count gives the expected
time stated after Theorem~\ref{thm:main}.
\end{proof}

\section{A learning consequence}\label{sec:learn}
Consider a shared interaction parameter $J$ in the feasible set
\[
 \mathcal B=\{J=J^\top,\ J_{ii}=0,\ \|J\|_F\le b\}.
\]
For each example we may use $M_\nu=P_\nu+J$, where
$P_\nu$ is any fixed rational positive semidefinite component
of rank at most $r_0$, including zero. It is not optimized.
Training example $\nu$ supplies features and external fields as
above, together with a nonempty set $B_\nu$ of allowed states
specified by a sublist at each site. Let $Z_{\nu,B_\nu}$ denote
the count on those sublists. A singleton sublist can encode an
observed label. A full sublist can encode a latent site.
Minimize empirical negative log likelihood
\[
 F(J)=\frac1m\sum_{\nu=1}^m
   \left(\log Z_\nu(J)-\log Z_{\nu,B_\nu}(J)\right).
\]
The features and fields are fixed and the number of sites is
common. Let $\langle\cdot,\cdot\rangle$ be the Frobenius pairing.

\begin{corollary}\label{cor:learn}
In deterministic time polynomial in the data bit length and
$1/\epsilon$, one can return a rational $J\in\mathcal B$ with
\[
 \max_{V\in\mathcal B}\langle\nabla F(J),J-V\rangle\le\epsilon .
\]
For fully observed labels this gives empirical loss within
$\epsilon$ of the global minimum over $\mathcal B$. With latent
sites the guarantee is first-order stationarity.
\end{corollary}
\begin{proof}
Work in the symmetric zero-block-diagonal subspace. The sufficient
statistic is the orthogonal projection of $s(a)s(a)^\top/2$
onto that subspace. Its norm is at most $n/2$. A log-count gradient
is its expectation, and its Hessian is the covariance operator,
of norm at most $n^2/4$. Hence $\|\nabla F\|_F\le n$ and $n^2$
is a valid Lipschitz bound for the gradient. In particular the
variation of $F$ on the feasible set is at most $2bn$, independently
of the magnitude of the fields.

Compute a rational gradient approximation $G$ of Frobenius error
at most $\epsilon/(32b)$ by two-site marginal estimates. For
example use entrywise absolute probability accuracy
$\epsilon/(64b n^2 M^2)$ with $M$ the largest state list size.
For each pair, the sum of at most $M^2$ errors multiplies features
of norm at most one. Taking a triangle bound across blocks and both
log counts suffices. Differences of log counts to a constant
fraction of the probability tolerance, followed by clipped
exponentiation, give this accuracy since true log probabilities
are nonpositive. Negative arguments below the log tolerance may
be rounded to probability zero.

Minimize $\langle G,V\rangle$ on $\mathcal B$ up to
$\epsilon/16$. For nonzero $G$ the exact direction is
$-bG/\|G\|_F$. Use an upper rational approximation to the norm
or return zero when $b\|G\|_F\le\epsilon/16$. Round entries toward
zero, preserving symmetry, with sufficient extra precision for the
total tolerance. These choices keep the direction feasible and can
be made with fixed polynomial bit length: for example approximate
the norm from above to additive $\epsilon/(64b)$ and incur at most
$\epsilon/64$ additional inner-product error by rounding the
direction. The threshold comparison can be done with squared norms.
For the resulting $V$, the computed gap
$\widehat g=\langle G,J-V\rangle$ is within $\epsilon/8$
of the true maximum, using diameter $2b$.

Start at zero. Stop if $\widehat g\le3\epsilon/4$.
Otherwise the true directional improvement is at least $\epsilon/2$.
With $\alpha=\epsilon/(16b^2 n^2)$, the feasible update
$J\leftarrow (1-\alpha)J+\alpha V$ decreases $F$ by at least
$\alpha\epsilon/2-2n^2 b^2\alpha^2\ge\alpha\epsilon/4$.
Thus a polynomial number of iterations suffices. Use a fixed
dyadic mesh for the returned directions and a common denominator
for the rational step. The bit length of the iterate then grows
at most linearly in the iteration count times these precision
bounds. For singleton label tuples the second log count is
affine. Convexity then bounds objective error by the gap.
\end{proof}

A restricted Boltzmann machine is included by intersecting
$\mathcal B$ with the subspace supported on visible--hidden edges
and projecting the statistic accordingly. This consequence does
not establish globally optimal training with missing labels,
statistical generalization, or an efficient dependence on a
growing interaction budget.

\section{Consequences, limits and related algorithms}
\paragraph{Graphical models.}
Counts of a clamped model and its unclamped parent give the
observed-data likelihood of a pairwise energy model, including
a restricted Boltzmann machine at dense scaling.
Taking logarithmic error tolerances proportional to the desired
likelihood error controls the log likelihood deterministically.
On the allowed lists, all one- and two-site posterior probabilities can be approximated
on the log scale by the same reduction, at polynomial cost in
the explicitly given state lists and inverse tolerance.
Arbitrary additional finite log weights pose no new counting
problem. These guarantees need not survive unrestricted
retraining of the interactions.

\paragraph{Other regimes.}
Yin and Zhang \cite{yz} give deterministic counting without a
bounded-degree assumption for several spin systems, including
zero-field Ising under a tree uniqueness margin. Shi \cite{shi} extends zero-field counting to edge-dependent weights throughout the closed tree uniqueness interval. These results allow bounded-degree systems with squared interaction mass growing linearly in $n$. Our class instead permits arbitrarily strong positive components, nonuniform fields and signed residuals beyond that interval. Liu et al.\
\cite{local} obtain exact local sampling under coupling independence
and accompanying hypotheses. Our algorithm does not use a local
uniqueness condition or a lower bound on conditional probabilities. In exchange we require the residual squared budget
\eqref{eq:profile}, and the algorithm processes the whole input.
The result gives no locality or small exponent guarantee.
In particular the total cost of the outer grid can be
large when $b$ is large. The purpose here is a polynomial
complexity guarantee. The computational checks in the supplement address proof
identities and the positive-mode integration. The general
complexity bound does not establish a practical speedup.

\section{When only the off-diagonal blocks are controlled}
\label{sec:offdiag-extension}

An interaction within one site can be moved into its log weights.
Consequently a small Frobenius distance to a low-rank positive
semidefinite matrix can depend on how the same model was written.
We show that it suffices to impose the approximation promise on
the interactions \emph{between} sites. No compatible diagonal,
including an approximate one, has to be supplied.

\begin{corollary}[Off-diagonal promise]\label{cor:offdiag-extension}
Use the site model of Theorem~\ref{thm:main}, with rational
symmetric interaction matrix $M$. Fix $b\ge1$ and $r_0\ge0$ as
there. Suppose that for some real matrices $A_i\in\R^{d\times r_0}$,
\begin{equation}\label{eq:offdiag-promise}
 \sum_{i\ne j}\|M_{ij}-A_iA_j^\top\|_F^2\le b^2.
\end{equation}
Then parts 1 and 3 of Theorem~\ref{thm:main} hold.
We do not claim the high-precision bound in part 2 from an
off-diagonal promise alone. There is no bound on
the magnitudes of the $A_i$ and no condition on the given
diagonal blocks. The exponent in the running time can depend
on $b,r_0$.
\end{corollary}

In this section only, $A_i$ denotes a loading matrix, unrelated to the residual $A$ in Section~\ref{sec:remove}. The reduction fixes at most $16r_0^2$ sites and finds rational
diagonal blocks for the remaining sites. The retained principal
matrix will have full Frobenius distance at most $10b$ from the
positive semidefinite matrices of rank at most $r_0$. In particular
there is no factor depending on the block width or the number of
states in a list. The algorithm never needs to identify the actual
loadings $A_i$.

\paragraph{Precedents and scope.}
Numbered citations in this paragraph and the next refer to the
linked full versions or preprints. The weighting step adapts coherence reduction
\cite[Lemma~1]{cohen} to whole sites. Musco, Musco and Woodruff
\cite[Theorem~39]{musco} use that principle to control missing
mass after deleting rows. Their Corollary~19 has an additive
term depending on the observed norm for block masks, which here
can be arbitrarily large compared with $b$. Their Theorems~45
and~47 give stronger relative guarantees for different scalar
diagonal problems. The rank parameter in the relative guarantee
of Woodruff and Yasuda \cite[Theorem~1.2]{wy} involves the rank
of the mask, which grows with the number of sites here.

Using two disjoint reference sets to predict a missing block
is related to the exact cross identity of Owen and Perry
\cite[Lemma~1]{owen} and the disjoint-minor argument of Cui
\cite[Theorem~3]{cui}.
Below a regularized version works even if the reference matrix
is singular. The freedom to condition on exceptional sites is
important. We do not obtain an unrestricted completion algorithm
that preserves the original rank on the entire data set.

\begin{lemma}[Two reference sets after deletion]\label{lem:offdiag-split}
Let $r=r_0\ge1$, $Q_i=A_i^\top A_i$, and $\tau=1/(16r)$.
There are a set $H$ of at most $16r^2$ sites, a positive
semidefinite matrix $S$ and a partition $L,R$ of all sites
such that
\begin{align}
 &Q_i\preceq\tau S\quad (i\notin H),\qquad
 t_i:=\tr(S^\dagger Q_i)\le\tau\quad (i\notin H),\qquad
 \sum_{i\notin H}t_i\le r, \label{eq:offdiag-ti}\\
 &\sum_{j\in L\setminus\{i\}} Q_j\succeq S/4,\qquad
 \sum_{j\in R\setminus\{i\}} Q_j\succeq S/4
 \quad\text{for every }i. \label{eq:offdiag-two}
\end{align}
Here $S^\dagger$ is the Moore--Penrose inverse. A family of at
most $4n$ partitions containing a suitable one can be constructed
without knowing the factors.
\end{lemma}

\begin{proof}
For $\gamma>0$ minimize
\[
 \log\det S_\gamma-\tau\sum_i\log w_i,\qquad
 S_\gamma=\gamma I+\sum_i w_iQ_i,\qquad 0<w_i\le1 .
\]
A minimum exists because the first term is bounded below and the
second diverges at zero. Differentiating in $\log w_i$ gives
\[
 w_i\tr(S_\gamma^{-1}Q_i)\le\tau
 \quad\text{with equality for }w_i<1.
\]
The sum of the left sides is at most $r$, so at most $r/\tau$
weights are below one. Along a subsequence as $\gamma\downarrow0$,
fix this exceptional set $H$ and let all weights converge.
Write $W_i$ for the limit of $w_iQ_i$ and $S=\sum_iW_i$.
Then $W_i=Q_i$ off $H$. At each positive $\gamma$, the trace
bound implies $w_iQ_i\preceq\tau S_\gamma$, so $W_i\preceq\tau S$.

Also $\tr(S^\dagger W_i)\le\tau$. Indeed, replace the inverse
in the trace bound by $(S_\gamma+aI)^{-1}$ for any $a>0$,
pass to the subsequential limit and then let $a\downarrow0$.
The range of $W_i$ lies in the range of $S$.
Summing these limiting traces gives $\operatorname{rank}S$
and proves \eqref{eq:offdiag-ti}.

Put $V_i=(S^\dagger)^{1/2}W_i(S^\dagger)^{1/2}$ and let $\Pi$
project onto the range of $S$. Then $\sum_iV_i=\Pi$ and
$\|V_i\|_{\op}\le\tau$. Assign each site to $L$ or $R$
by unbiased pairwise independent bits. The centered sum satisfies
\[
 \E\left\|\sum_{i\in L}V_i-\Pi/2\right\|_F^2
 =\tfrac14\sum_i\tr(V_i^2)\le r\tau/4=1/64 .
\]
Thus some assignment gives Frobenius error at most $1/8$ on
both sides. Deleting any one site leaves each sum at least
$(3/8-\tau)\Pi\succeq\Pi/4$. Conjugate by $S^{1/2}$ and use
$W_j\preceq Q_j$ to obtain \eqref{eq:offdiag-two}. For the
claimed family label the sites by distinct binary vectors of
length $\lceil\log_2 n\rceil$ and use every affine binary form
modulo two. The uniform choice is unbiased and pairwise
independent, as the two evaluation constraints for distinct
vectors have rank two. This also works for $n=1$, with just
the two constant forms.
\end{proof}

\paragraph{Constructing the diagonal.}
Set $E_{ij}=M_{ij}-A_i A_j^\top$ off the diagonal and $E_{ii}=0$,
and let $\varepsilon_i=\|E_{i,:}\|_F$. For any candidate partition and
site $i$, remove $i$ from both sides to obtain $L_i,R_i$.
Use only observed blocks to form
\[
 B=M_{L_i,R_i},\quad C=M_{i,R_i},\quad D=M_{L_i,i},\qquad
 T=B^\top(BB^\top+b^2 I)^{-1}.
\]
Take the reconstructed diagonal block to be
$P_i=(CTD+(CTD)^\top)/2$. Empty reference sets give the zero
block. The sets $L_i,R_i$ can include exceptional sites. Their
interactions are used \emph{before} those sites are fixed.

\begin{lemma}[Error on the retained diagonal]\label{lem:offdiag-error}
For the partition and $H$ in Lemma~\ref{lem:offdiag-split},
\[
 \left(\sum_{i\notin H}\|P_i-A_i A_i^\top\|_F^2\right)^{1/2}
 \le8b .
\]
\end{lemma}

\begin{proof}
Fix $i\notin H$. Use $A_U$ for the vertical stack of the
$A_j$ on $U$. There are matrices $F,G$ with
\[
 A_i=F A_{L_i}=G A_{R_i},\qquad
 \|F\|_F,\|G\|_F\le2\sqrt{t_i}.
\]
Indeed $A_{L_i}^\top A_{L_i}\succeq S/4$, and every row of
$A_i$ lies in the range of $S$, viewed as a column.
Take $F=A_i A_{L_i}^\dagger$. For each such row $x^\top$,
\[
 x^\top (A_{L_i}^\top A_{L_i})^\dagger x
 =\sup_v(2x^\top v-\|A_{L_i}v\|^2)
 \le4x^\top S^\dagger x .
\]
Summing gives the squared norm bound. The right side is treated
identically.

Write $B_*=A_{L_i} A_{R_i}^\top$. Then
$F B_*G^\top=A_i A_i^\top$ and
\[
 C=FB+e,\qquad D=BG^\top+f,\qquad
 \|e\|_F,\|f\|_F\le \varepsilon_i+2b\sqrt{t_i}=:u .
\]
For example $e=E_{i,R_i}-F E_{L_i,R_i}$, and symmetry gives
the same row error in the other bound.
By applying the scalar singular-value formula
$s\mapsto s/(s^2+b^2)$,
\[
 \|BT\|_{\op},\|TB\|_{\op}\le1,\quad
 \|T\|_{\op}\le(2b)^{-1},\quad \|BTB-B\|_{\op}\le b/2.
\]
Expansion, $\|B-B_*\|_{\op}\le b$ and orthogonal projection
onto the symmetric matrices give
\begin{align*}
 \|P_i-A_iA_i^\top\|_F
 &\le 6bt_i+4\sqrt{t_i}\,u+u^2/(2b)\\
 &=16bt_i+6\varepsilon_i\sqrt{t_i}+\varepsilon_i^2/(2b)
 \le20bt_i+3\varepsilon_i^2/b .
\end{align*}
Take the Euclidean norm over $i\notin H$.
By \eqref{eq:offdiag-ti}, $\sum_{i\notin H}t_i^2\le\tau r=1/16$,
and $(\sum_i \varepsilon_i^4)^{1/2}\le\sum_i \varepsilon_i^2\le b^2$. Thus the
bound is $5b+3b$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:offdiag-extension}]
If $r_0=0$ move the given diagonal into the fields and apply
Theorem~\ref{thm:main} directly. Otherwise enumerate all
$H$ of size at most $16r_0^2$ and the partitions in
Lemma~\ref{lem:offdiag-split}. For each pair form the
symmetric matrix $N$ on the retained sites with the original
off-diagonal blocks and the reconstructed $P_i$ on the diagonal.
For one such pair, Lemma~\ref{lem:offdiag-error} and
\eqref{eq:offdiag-promise} imply
\[
 \|N-A_{H^c} A_{H^c}^\top\|_F\le 9b .
\]
We test the \emph{full} matrix $N$ without the unknown factors.
Use the rational plane rotations of the main proof to obtain
$\widetilde N$ with a rational orthogonal diagonalization and
$\|N-\widetilde N\|_F\le b/4$. Keep its $r_0$ largest positive
eigenvalues, or all if fewer, and set the others to zero.
The resulting rational matrix $P$ minimizes Frobenius distance
to $\widetilde N$ among positive semidefinite matrices of rank at
most $r_0$, by the eigenvalue distance inequality for symmetric
matrices, with equality attained in a common eigenbasis.
Accept if $\|N-P\|_F\le 10b$, using squared rational norms.
The good pair passes by two triangle inequalities. Every passing
pair suffices, since the predicate certifies the premise of
Theorem~\ref{thm:main} with budget $10b$. There is no need to
recover a particular hidden diagonal or set of exceptional sites.

The only input to the reconstruction is rational.
The ridge inverse uses rational systems with polynomial bit
bounds by the determinant formula. In the plane rotations,
a bound on $\|N\|_F$ appears through its logarithm in the bit
and iteration counts. An integer bound with polynomial bit
length is available by summing the absolute entries. Neither
the real weights in the existence proof nor their conditioning
affect the construction. There are at most
$4n\sum_{j\le16r_0^2}\binom nj$ trials.

For the accepted pair sum over the assignments on $H$. There
are at most $(\max_i|\mathcal A_i|)^{16r_0^2}$ of them.
Given such an assignment $a_H$, keep its constant energy
terms. On site $i\notin H$ change the log weight of a state
with feature $s$ by
\[
 \tfrac12 s^\top(M_{ii}-P_i)s
 +\sum_{j\in H}s^\top M_{ij}s_j(a_j).
\]
This makes the energy with $N$ identical to the original energy
at every completion. The empty retained system has count one
before its constant is restored. Combine the resulting log counts
by maximum-shifted log-sum-exp. Its supremum-norm Lipschitz
constant one allows half the tolerance for the separate counts
and half for combining them. If a scaled relative approximation
is wanted, take the largest of the branch log shifts, including
the corresponding constant energy. The bound on the remaining
scaled log count grows by at most the logarithm of the number
of branches relative to the largest branch bound.

Finally, every further conditioning restricts
\eqref{eq:offdiag-promise} to a principal set and changes only
fields and constants on that set. The same reduction therefore
provides the conditional log counts for the rational proposal
and final rejection step of Theorem~\ref{thm:main}. This gives
perfect sampling without having to sample an irrational branch
probability directly. The trial and assignment bounds above
cost a factor $N^{O(1+r_0^2)}$. Each trial has polynomial bit
cost of absolute degree, and each accepted branch uses the
bounds of Theorem~\ref{thm:main} with budget $10b$.
\end{proof}

\section{Computational verification}
The supplement \texttt{Counting-v4.zip} contains the programs,
fixed inputs or seeds, reference logs, and a reproduction guide
in \texttt{README.md}. The programs test steps at which finite precision,
degeneracies or counting the same contribution more than once
could invalidate an implementation. None substitutes for
the complexity argument. In particular, the worst-case cutoff
for the number of sites outside the interpolation in
Section~\ref{sec:trunc} is impractical.

\paragraph{Positive modes.}
We implemented the arrangement, grid and local log sums when
the residual is zero. The code computes chamber comparisons,
lattice indices, shifts and quadratic terms over the rationals.
Transcendental functions use multiprecision floating point.
Exact enumeration on 54 models in dimensions one to three
checked all 7,482 states against Lemma~\ref{lem:cover}, including
a signed residual in the energy comparison.
Ten separate grid evaluations agreed with finite state sums
within the requested tolerances of $2^{-p}$, $8\le p\le160$.
In a stress test one site has labels with pairs
$(h,u)=(0,0),(-t^2/2,t),(-t^2/2,t)$ and $C=1$.
The log count is $\log 3$ even as the two Gaussian centers
separate. With $p=80$, each of $t=2^{20},2^{128},2^{512}$
used 1,362 distinct lattice points.
For 96 signs with $u_i(a_i)=a_i/8$, zero fields and $C=1$,
the method used 883 grid points at $p=64$. The absolute
difference from a high-precision binomial sum was below
$2\cdot10^{-45}$. These are numerical comparisons, without
directed rounding.

\paragraph{Residual and recovery checks.}
Exact tests compared 1,440 pruned searches with exhaustion
and checked 57,195 prefixes. Separate tests checked rational
rotations and mixed moments through dimension 96. On 24,452
small rational spectrum--rank pairs plus five extreme-scale cases,
the split of Section~5.1 met the tail, cutoff, column-count and
rescaling bounds. This test starts from a diagonalization. Full
inclusion--exclusion agreed with enumeration in 36 six-site
models to log error below $2\cdot10^{-14}$. A separate
test checked the rejection identity at 4,096 configurations
using small reference counts.
For the missing diagonal, 48 rational tests compared the
direct regularized cross product with a Gram matrix formula.
Five systems with 129 sites each tested the error on all
128 retained sites with known loadings and signed residuals.
The test supplied a suitable partition to isolate the
reconstruction step. It did not search over the exceptional sets.

\paragraph{Combined diagnostic.}
A further test combined the positive grid with the full signed
residual expansion in ten four-spin problems with supplied factors.
Loadings ranged up to $2^{512}$. Converting the unshifted fields
directly to machine precision overflowed at the largest magnitude.
The test therefore subtracts maxima in rational arithmetic and
saturates only local nonlinearities in the floating-point check.
The maximum absolute log discrepancy fell from about $1.27\cdot10^{-3}$
at order zero to below $1.8\cdot10^{-15}$ with all subsets.
The code and its numerical cutoffs are specified in the supplement.
These small comparisons do not measure general running time.

\section*{AI usage}
OpenAI's ChatGPT and Codex were used throughout the research
and writing of this paper. The prompts requested connections
between recent mathematics and machine learning, comparisons with
prior work, candidate theorems and proofs, attempts to falsify the
claims, and reproducible tests. The systems contributed to problem
selection, the reductions and proofs in Sections 1--9, the
literature review, the code and checks in Section 10, and manuscript
revision. Numerical checks illustrate individual steps. The
mathematical claims depend on the proofs.


\begin{thebibliography}{99}
\bibitem{zonotope}
J.-A. Ferrez, K. Fukuda and Th. M. Liebling.
\href{https://doi.org/10.1016/j.ejor.2003.04.011}{Solving the fixed
rank convex quadratic maximization in binary variables by a parallel
zonotope construction algorithm}. European Journal of Operational
Research 166(1), 35--50, 2005.
\bibitem{park}
S. Park, E. Yang, S.-Y. Yun and J. Shin.
\href{https://proceedings.mlr.press/v97/park19c.html}{Spectral
approximate inference}. ICML, PMLR 97, 5052--5061, 2019.
\bibitem{cohen}
M. B. Cohen, Y. T. Lee, C. Musco, C. Musco, R. Peng and A. Sidford.
\href{https://doi.org/10.1145/2688073.2688113}{Uniform sampling for matrix
approximation}. ITCS, 181--190, 2015.
\href{https://arxiv.org/abs/1408.5099}{Full version, arXiv:1408.5099}.
\bibitem{cui}
K. Cui. The exact principal submatrix threshold for factor analysis.
Hexagon, 28 December 2026. \url{https://hexagonmath.org/2612.10396v2}.
\bibitem{musco}
C. Musco, C. Musco and D. P. Woodruff.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2021.6}{Simple heuristics yield
provable algorithms for masked low-rank approximation}.
ITCS, LIPIcs 185, 6:1--6:20, 2021.
\href{https://arxiv.org/abs/1904.09841}{Full version, arXiv:1904.09841}.
\bibitem{owen}
A. B. Owen and P. O. Perry.
\href{https://doi.org/10.1214/08-AOAS227}{Bi-cross-validation
of the SVD and the nonnegative matrix factorization}.
Annals of Applied Statistics 3(2), 564--594, 2009.
\href{https://artowen.su.domains/reports/cvsvd.pdf}{May 2008 version}.
\bibitem{wy}
D. P. Woodruff and T. Yasuda.
\href{https://proceedings.mlr.press/v235/woodruff24b.html}{Reweighted solutions for
weighted low rank approximation}. ICML, PMLR 235, 53234--53250, 2024.
\href{https://arxiv.org/abs/2406.02431}{Full version, arXiv:2406.02431}.
\bibitem{critical}
A. Galanis, D. \v Stefankovi\v c and E. Vigoda.
\href{https://arxiv.org/abs/2603.21406}{Critical window for approximate
counting in dense Ising models}. arXiv:2603.21406, 2026.
\bibitem{perfect}
A. G\"obel, J. Liu, P. Manurangsi and M. Pappik.
\href{https://arxiv.org/abs/2410.00882v2}{Perfect sampling from rapidly
mixing Markov chains}. arXiv:2410.00882v2, 2024.
\bibitem{jvv}
M. R. Jerrum, L. G. Valiant and V. V. Vazirani.
\href{https://doi.org/10.1016/0304-3975(86)90174-X}{Random generation
of combinatorial structures from a uniform distribution}.
Theoretical Computer Science 43, 169--188, 1986.
\bibitem{klr}
F. Koehler, H. Lee and A. Risteski.
\href{https://arxiv.org/abs/2202.08907}{Sampling approximately
low-rank Ising models: MCMC meets variational methods}.
\href{https://proceedings.mlr.press/v178/koehler22a.html}{COLT, PMLR 178, 4945--4988, 2022}.

\bibitem{local}
H. Liu, C. Wang, Y. Yin and C. Zhou.
\href{https://arxiv.org/abs/2612.31093}{Exact local sampling
from coupling independence}. arXiv:2612.31093, 2026.
\bibitem{lu}
H. Lu, R. M. Freund and Y. Nesterov.
\href{https://arxiv.org/abs/1610.05708}{Relatively smooth
convex optimization by first-order methods, and applications}.
\href{https://doi.org/10.1137/16M1099546}{SIAM Journal on Optimization 28(1), 333--354, 2018}.
\bibitem{shi}
K. Shi. An FPTAS for the critical Ising model.
Hexagon, 14 December 2026. \url{https://hexagonmath.org/2612.02142v2}.
\bibitem{yi}
Z. Yi.
\href{https://arxiv.org/abs/2609.04079}{Diffuse Gaussian truncation
for deterministic approximate counting}. arXiv:2609.04079, 2026.
\bibitem{yz}
Y. Yin and X. Zhang.
\href{https://arxiv.org/abs/2611.41741}{Deterministic approximate
counting beyond bounded degree}. arXiv:2611.41741, 2026.
\end{thebibliography}
\end{document}